\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\definecolor{ink}{HTML}{193452}
\definecolor{jade}{HTML}{00685D}
\definecolor{muted}{HTML}{637483}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,unicode]{hyperref}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\dd}{\mathrm d}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\title[Counting solutions of the Dziobek equations]{Counting isolated real solutions of the Dziobek equations and complex isolation at irrational exponents}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother
\hypersetup{pdfauthor={Kefeng Liu and Yangshanshan Liu},pdftitle={Counting isolated real solutions of the Dziobek equations and complex isolation at irrational exponents}}
\begin{document}
\begin{abstract}
For every nonzero real force exponent we bound the number of isolated real solutions of the reduced Dziobek equations in terms of the number of bodies alone. Our count uses a regular value perturbation and a Rolle argument on an open polynomial domain. We compare two descriptions of the same zero set. Passing from absolute edge powers to squared distance ratios removes one logarithmic equation and gives an explicit saving. At irrational exponents we also prove complex analytic isolation at every real solution on the branches extending the real powers. The bound then covers all real solutions, including those with zero coordinates and those without a Euclidean realization. No nonsingularity condition on the original equations is required.
\end{abstract}
\maketitle

\section{Introduction}

In the $N$-body problem let $N\ge4$, $m_i>0$, $M=\sum_i m_i$, $c=M^{-1}\sum_i m_i q_i$ and $r_{ij}=|q_i-q_j|>0$. We consider the equations
\[
 \ddot q_i=\sum_{j\ne i}m_j(q_j-q_i)r_{ij}^{-A},\qquad A=\alpha+2 .
\]
Write $U_\alpha=\sum_{i<j}m_im_jr_{ij}^{-\alpha}$ for all real $\alpha$. For $\alpha>0$ the force potential is $U_\alpha/\alpha$. At $\alpha=0$ the force potential is $-\sum_{i<j}m_im_j\log r_{ij}$, whereas $U_0$ is a constant used in the identity below. A central configuration satisfies
\begin{equation}\label{force}
 \sum_{j\ne i}m_j(q_i-q_j)r_{ij}^{-A}=\lambda(q_i-c).
\end{equation}
These configurations give homothetic solutions. We retain labels and identify configurations by translations, orthogonal maps and positive dilations. A Dziobek configuration has affine dimension exactly $N-2$. We allow affinely dependent $(N-1)$-point subsets.

Pairing \eqref{force} with $m_i(q_i-c)$ and summing gives $\lambda I=U_\alpha>0$, with $I=\sum_i m_i|q_i-c|^2$. A dilation by $t>0$ replaces $\lambda$ by $t^{-A}\lambda$. Throughout we assume $A\ne0$, so there is a unique scale with $\lambda=M$. We use this scale for the Gale equations. When we impose $I=1$ we rescale again and allow $\lambda$ to vary. All statements outside the usual potential range refer to \eqref{force} directly. Put
\[
 \varepsilon=\operatorname{sgn} A,\qquad
 \nu=2/A,\qquad \beta=1-\nu=\alpha/(\alpha+2).
\]
Here $A$ is the force exponent, $-\nu$ converts the normalized force factors into squared distances, and $\beta$ will be the power in a constrained critical point problem. It is irrational exactly when $A$ is irrational.

\subsection*{The reduced problem}
On the following open subset of a mass hyperplane define
\[
 \mathcal H=\left\{\delta\in\R^N:
 \sum_i m_i\delta_i=0,\quad Q_{ij}=1-\varepsilon\delta_i\delta_j>0
                    \ \ (i<j)\right\},\qquad
 R_i=\sum_{j\ne i}m_j\delta_j Q_{ij}^{-\nu}.
\]
We study the real solutions of
\begin{equation}\label{rows}
 \delta\in\mathcal H,\qquad R_1=R_2=\cdots=R_N .
\end{equation}
Every Dziobek shape scaled to $\lambda=M$ gives a nonzero solution up to an overall sign, with $Q_{ij}=r_{ij}^{-A}$, by Section~\ref{gale}. System \eqref{rows} includes the origin. How many of its real solutions are isolated, even if they do not come from any configuration?

\subsection*{Main results}
Write
\[
 \begin{gathered}
 p=\binom N2,\quad n=N-1,\quad k=p-1,\quad D=2p+3,\quad L=2p+k,\\
 \mathcal B_N=2^{k(k+1)/2}D^n(nD+L+2)^k .
 \end{gathered}
\]
\begin{thm}\label{count}
For every real $A\ne0$ the number of isolated real solutions of \eqref{rows} is at most $\mathcal B_N$. If $A$ is irrational, this bounds the entire reduced real solution set, and the number of Dziobek similarity classes is at most $\lfloor(\mathcal B_N-1)/2\rfloor$.
\end{thm}

The bound comes from a graph with $k$ squared distance ratios. We compare it with a second bound $B_N^{\rm abs}$ obtained by retaining all $p$ absolute powers in exactly the same row equations. For $T=nD+3p+1$ the quotient is
\begin{equation}\label{saving}
 \frac{B_N^{\rm abs}}{\mathcal B_N}=2^p T(1+1/T)^p .
\end{equation}
The bounds for isolated points in Section~\ref{ratios} hold for every nonzero real exponent. Only the passage from isolated points to the entire real zero set uses the next result.

\begin{thm}\label{isolation}
Suppose $A$ is irrational. At each real solution of \eqref{rows} choose the local holomorphic logarithms of $Q_{ij}$ taking their real values at that point. On the complex mass hyperplane the corresponding holomorphic row differences have an isolated common zero there.
\end{thm}

Isolation concerns the underlying zero set. It does not assert invertibility of the row Jacobian. Real finiteness alone would not imply the complex statement, as $x^2+y^2=0$ illustrates.

\subsection*{Critical points and recovery of the Gale vector}
The row equations have a variational interpretation. Put
\[
 \Phi(\delta)=\sum_{i<j}m_i m_j Q_{ij}^{\beta}.
\]
For $\beta\ne0$ we have $\partial_i\Phi=-\varepsilon\beta m_i R_i$. Since $m$ is normal to the mass hyperplane, \eqref{rows} is equivalent to criticality of $\Phi$ on $\mathcal H$. When $A=2$ we have $\beta=0$ and $\Phi$ is constant, so this characterization fails.

The values $Q_{ij}$ determine the off-diagonal products $\delta_i\delta_j=\varepsilon(1-Q_{ij})$. Multiplying the mass constraint by $\delta_i$ gives
\begin{equation}\label{squares}
 m_i\delta_i^2=-\sum_{j\ne i}m_j\delta_i\delta_j .
\end{equation}
Thus the $Q_{ij}$ determine the entire matrix $\delta\delta^T$. If all off-diagonal products vanish, this identity forces $\delta=0$. Otherwise the matrix determines the real vector $\delta$ up to a common sign. The derivation of \eqref{squares} requires no division by a coordinate and remains valid on the complex mass hyperplane. We use it twice in Section~\ref{complex}.

\subsection*{Scope of the count}
Natrup, Wang and Wang~\cite[Thm.~2.1]{NWW25} state bounds for nondegenerate planar central configurations with $\alpha\ge0$. Their construction uses two exponentials per edge \cite[Lemma~2.2 and (2.6)--(2.8)]{NWW25}. We use their work for context only. Theorem~\ref{count} counts isolated real vectors in a specific system of $N-1$ variables, allowing singular zeros and both signs of $A$. Our numerical comparison \eqref{saving} keeps this system and this notion of isolation fixed.

Section~\ref{rolle} gives a counting lemma for nonsingular zeros. In Section~\ref{ratios} we apply it twice, perturbing a sum of squares on each graph to obtain regular gradient equations. Section~\ref{germs} proves a lemma on logarithmic differentials for holomorphic germs, using positivity only at the real base point. In Section~\ref{complex} we apply this lemma to the row equations to prove complex isolation. For irrational $A$ the isolated-point bound therefore covers every real solution.

\section{Gale reduction and its sign}\label{gale}

For the Newtonian rank-one equation see Moeckel~\cite[\S2.12, Prop.~2.12.2 and (2.54)--(2.60)]{Moe15}. For $A>0$, Albouy, Fu and Sun~\cite[\S2, Lemma~4.1 and (4.3)]{AFS08} give the Dziobek equations and the sign of the coefficient, with their $a=-A/2$. We use the Gale normalization given for five Newtonian bodies in \cite[\S2.1]{LL26}. The following derivation covers arbitrary $N\ge4$ and both signs of $A$.

Take coordinates in the affine span and let $\mathcal X$ have rows $(1,q_i^T)$. Then $\rk\mathcal X=N-1$. Choose a generator $\Delta$ of $\ker\mathcal X^T$, so that $\sum_i\Delta_i=0$ and $\sum_i\Delta_i q_i=0$. Define a symmetric matrix by
\[
W_{ij}=m_im_j(r_{ij}^{-A}-1)\quad(i\ne j),\qquad
 W_{ii}=-\sum_{j\ne i}W_{ij}.
\]
Since $\sum_{j\ne i}m_j(q_i-q_j)=M(q_i-c)$, the equations give $W\mathcal X=0$. Thus $W=\kappa\Delta\Delta^T$. If $\kappa=0$ all distances are one. But
\begin{equation}\label{gram}
 (q_i-q_1)\cdot(q_j-q_1)
 =\tfrac12(r_{1i}^2+r_{1j}^2-r_{ij}^2)
\end{equation}
would then give a Gram matrix of order $N-1$ with diagonal one and off-diagonal entries $1/2$, of rank $N-1$. This contradicts the assumed dimension.

Let $z_i=\Delta_i/m_i$. Then $r_{ij}^{-A}=1+\kappa z_i z_j$ and $\sum_{i<j}\Delta_i\Delta_j r_{ij}^2=0$ by the affine relations. If $\kappa/A>0$, the function $h(t)=(1+\kappa t)^{-2/A}$ decreases strictly on the interval $1+\kappa t>0$. Thus $th(t)\le t$, strictly for $t\ne0$. At least two entries of $\Delta$ are nonzero. Apply the inequality to each $z_iz_j$, multiply by $m_im_j$ and sum to obtain
\[
 0=\sum_{i<j}\Delta_i\Delta_jr_{ij}^2
 <\sum_{i<j}\Delta_i\Delta_j=-\tfrac12\sum_i\Delta_i^2<0 .
\]
Hence $\operatorname{sgn}\kappa=-\varepsilon$. Set $\delta_i=\sqrt{|\kappa|}\,\Delta_i/m_i$. This vector is independent of the generator up to a common sign, and
\[
 \sum_i m_i\delta_i=0,\qquad \sum_i m_i\delta_i q_i=0,\qquad
 Q_{ij}=r_{ij}^{-A}.
\]
Expanding the squared distances now gives $R_i=\sum_jm_j\delta_j|q_i-q_j|^2=\sum_j m_j\delta_j|q_j|^2$. This proves \eqref{rows}. Conversely, for purposes of counting, a reduced vector prescribes at most one shape by $r_{ij}=Q_{ij}^{-1/A}$ and \eqref{gram}. Realizability requires a Euclidean Gram matrix of the prescribed rank. In particular the origin gives all distances one and cannot occur in dimension $N-2$.

\section{A count on a positive polynomial domain}\label{rolle}

We use the Khovanskii--Rolle method \cite{Kho91}. For the Jacobian and curve terms, compare Theorem~3.3 in the preprint version of Bihan and Sottile~\cite{BS07}. Their Gale dual describes relations among monomial exponents. Our Gale vector comes from an affine relation among the positions. We prove the following estimate directly, including the contribution of the boundary at each step.

\begin{lemma}\label{logcount}
Let $h_1,\ldots,h_a$ be nonzero real polynomials in $d$ variables with sum of degrees at most $L$, and set $\Omega_+=\{w:h_i(w)>0\ \forall i\}$. Consider $d-j$ polynomial equations of degree bounds $D_i\ge1$ and $j$ equations whose left sides are constants plus real linear combinations of the $\log h_i$. Assume $0\le j\le d$, put $P=\sum_i D_i$ and use the convention that an empty product is one. The number of common real zeros in $\Omega_+$ with nonsingular Jacobian is at most
\begin{equation}\label{bound}
 2^{j(j+1)/2}\left(\prod_i D_i\right)(P+L+2)^j .
\end{equation}
\end{lemma}
\begin{proof}
For $j=0$ use the affine B\'ezout bound. Even in the presence of positive-dimensional components, any finite selection of nonsingular zeros persists under a generic small coefficient perturbation.

For $j>0$ choose a finite set of nonsingular zeros. Denote the last logarithmic equation by $g=0$ and the remaining map by $H$. By Sard's theorem choose an arbitrarily small regular value $c$ of $H$. The chosen zeros persist as distinct simple zeros of $g$ on the smooth curve $H^{-1}(c)$ by the implicit function theorem. Let $S=\prod_i h_i$. The function
\[
 \chi(w)=|w|^2+\sum_i h_i(w)^{-1}
\]
has compact sublevel sets in $\Omega_+$ because the norm is bounded and every $h_i$ stays bounded away from zero there. Choose a large regular value $R$ of its restriction to the curve so that all the continued zeros lie in $\{\chi<R\}$. The truncated curve is a compact one-manifold, hence a finite union of circles and closed intervals. Every endpoint is a nonsingular joint zero of $H-c$ and
\[
 S(\chi-R)=S(|w|^2-R)+\sum_i S/h_i ,
\]
a polynomial of degree at most $L+2$. Multiplication by $S>0$ preserves transversality at the endpoints.

Consider
\[
 J=S\det\frac{\partial(H,g)}{\partial w}.
\]
It is a polynomial of degree at most $P+L$. Indeed, expand the exterior product of the differential rows. Each logarithmic differential contributes a sum of multiples of $\dd h_i/h_i$. Any term repeating a differential $\dd h_i$ vanishes. A single factor $S$ therefore clears the denominators. Each differentiated polynomial costs at most its assigned degree, and the factors $h_i$ and their derivatives cost at most $L$ in all. The cofactors of $DH$ give a nonvanishing oriented tangent field on the curve, with the sign chosen so that $J$ is the corresponding derivative of $g$ multiplied by $S$.

Join consecutive selected zeros on each interval, and join them cyclically on each circle. A circle with one selected zero gives a whole turn back to that point. On the interior of each such arc $J$ takes both signs, since $g$ agrees at the endpoints and is nonconstant by simplicity. Thus a common sufficiently small $\tau>0$ is attained by $J$ inside every arc. By Sard's theorem we may choose $\tau$ to be a regular value on the curve. This supplies distinct nonsingular solutions of $H=c$, $J=\tau$. On each interval carrying selected points we may still need one point, supplied by one of its endpoints.

Both new systems have $j-1$ logarithmic equations and one more polynomial with degree budget $D_*=P+L+2$. Applying induction to each bounds the size of the selected set by
\[
 2\cdot2^{(j-1)j/2}\left(\prod_i D_i\right)D_*
 (P+D_*+L+2)^{j-1}
 =2^{j(j+1)/2}\left(\prod_i D_i\right)D_*^j .
\]
This proves \eqref{bound} since the finite selection was arbitrary.
\end{proof}

\section{Two counts of the same isolated real solutions}\label{ratios}
\subsection{Squared distance ratios}
\begin{proof}[Proof of Theorem~\ref{count}]
Eliminate $\delta_N=-\sum_{i<N}m_i\delta_i/m_N$ and write $z=(\delta_1,\ldots,\delta_n)$. For an unordered edge $e$ the polynomial $Q_e$ in $z$ has degree at most two. Fix one edge $e_0$ and put
\[
 u_{e_0}=1,\qquad
 u_e=(Q_e/Q_{e_0})^{-\nu}\quad(e\ne e_0).
\]
For a physical solution $u_e=r_e^2/r_{e_0}^2$ is a squared distance ratio. For a vector with no Euclidean realization, $u_e$ is still a well-defined positive number, with no associated geometric edge lengths. The graph of the $k$ new variables in the region $Q_e>0$, $u_e>0$ is exactly
\begin{equation}\label{logs}
 \ell_e=\log u_e+\nu(\log Q_e-\log Q_{e_0})=0\qquad(e\ne e_0).
\end{equation}
Dividing the row differences by the positive $Q_{e_0}^{-\nu}$ gives
\[
 P_i=\sum_{j\ne i}m_j\delta_j u_{ij}-
      \sum_{j\ne N}m_j\delta_j u_{Nj}\quad(1\le i\le n),\qquad
 F=\sum_{i=1}^{n} P_i^2.
\]
Thus $\deg P_i\le2$, $\deg F\le4$. On the graph the real solutions are exactly the zeros of $f(z)=F(z,u(z))$. Here the sum of squares is used only on the real graph.

Choose any finite nonempty set of isolated zeros and disjoint closed balls about them inside the domain. Choose each radius $r_j$ small enough that the boundary minimum $c_j$ of $f$ is positive. For $\|b\|<\min_j c_j/r_j$ comparison with the center gives an interior minimum of $f(z)-b\cdot z$ in every ball. Choose such a $b$ that is a regular value of $\nabla f$ by Sard's theorem. Each ball now supplies a distinct solution of $\nabla f=b$ with invertible Hessian.

Put $Q=\prod_e Q_e$. On the graph these gradient equations are equivalent to the following polynomial equations in $z,u$,
\begin{equation}\label{reg}
 G_i=Q(F_{z_i}-b_i)-\nu\sum_{e\ne e_0} F_{u_e}u_e
 \left(\frac{Q}{Q_e}\partial_i Q_e-
       \frac{Q}{Q_{e_0}}\partial_i Q_{e_0}\right)=0 .
\end{equation}
Each degree is at most $2p+3=D$. In the sum the degree bound is $3+1+2(p-1)+1$, including the derivative of the quadratic. Since $\partial_u\ell=\diag(1/u_e)$ is invertible, the Schur complement in the Jacobian of \eqref{reg}, \eqref{logs} is the derivative of $G$ restricted to the graph. At a selected minimum it equals $Q\,\mathrm{Hess}(f)$ because the factor $\nabla f-b$ vanishes. Thus each such joint zero is nonsingular in $n+k$ variables.

Apply Lemma~\ref{logcount} with $d=n+k$, $j=k$ and $D_i=D$. The $p$ polynomials $Q_e$ and $k$ coordinate functions $u_e$ have total degree at most $2p+k=L$. Formula \eqref{bound} gives $\mathcal B_N$, independently of the chosen balls. For irrational $A$ all real solutions are isolated by Theorem~\ref{isolation}. The origin is a solution. All other solutions pair under $\delta\mapsto-\delta$, and distinct physical shapes cannot share a pair by \eqref{gram}. This proves the claimed bound.
\end{proof}

\subsection{Absolute edge powers}
For a direct comparison keep all $p$ variables $v_e=Q_e^{-\nu}$ and impose $\log v_e+\nu\log Q_e=0$. Define $P_i$ and $F$ by the row sums in Section~\ref{ratios}, with all $u_e$ (including $u_{e_0}$) replaced by the variables $v_e$. On the new graph this sum of squares is $Q_{e_0}^{-2\nu} f$. This positive factor preserves the real zero set in $z$, and projection from either graph is a homeomorphism. In particular the isolated real solutions being counted are identical.

Apply the regular value perturbation to this new sum of squares on its own graph. The gradient equations after clearing denominators become
\[
 Q(F_{z_i}-b_i)-\nu\sum_e F_{v_e}v_e\,\frac{Q}{Q_e}
                 \partial_iQ_e=0 .
\]
Their degrees are still bounded by $D$. The logarithmic block is $\diag(1/v_e)$, so the same Schur complement argument gives nonsingularity at the selected minima. This time $d=n+p$, $j=p$ and the sum of degrees defining the positive domain is at most $3p$. Lemma~\ref{logcount} yields
\[
 B_N^{\rm abs}=2^{p(p+1)/2}D^n(nD+3p+2)^p .
\]
With $T=nD+3p+1$ we have $\mathcal B_N=2^{p(p-1)/2}D^nT^{p-1}$. Division proves \eqref{saving}. Both base-two logarithms are $p^2/2+O(p\log p)$, and their difference is
\[
 p+\log_2 T+p\log_2(1+1/T)=p+O(\log p).
\]
For instance, at $N=4$ we have $T=64$ and $\mathcal B_4=118747255799808000$. These are uniform estimates. We make no claim of sharpness.

\subsection*{Limits of the comparison}
Both estimates count isolated points of the exact reduced system. They give no estimate here for positive-dimensional components or for solutions with a residual tolerance. We have not shown that isolation among realizable shapes implies isolation in the larger reduced set. For rational $A$ we therefore assert the bound only for isolated reduced solutions.

\section{An irrational-power lemma for holomorphic germs}\label{germs}

Let $\mathcal F$ be the field of meromorphic germs at zero in one complex variable. If $K\subset\mathcal F$ is finitely generated over $\CC$, write $\Omega_K=\Omega^1_{K/\CC}$. Put $\dd\log f=\dd f/f$. Differentiation along the actual parameter gives a $K$-linear map $\partial:\Omega_K\to\mathcal F$ with $\partial(\dd h)=\dot h$. The derivative need not preserve $K$.

\begin{lemma}\label{powers}
Let $x_1,\ldots,x_p$ be holomorphic germs with $x_j(0)>0$, let $\beta\in\R\setminus\Q$, and take $y_j=x_j^\beta$ using the indicated real logarithms at the base point. Put $K=\CC(x,y)$ and let $a_j>0$ be constants. If
\[
 \eta=\sum_j a_j y_j\,\dd\log x_j,\qquad
 \dd\eta=0\quad\text{in }\bigwedge^2\Omega_K ,
\]
then every $x_j$ is constant.
\end{lemma}

\begin{proof}
The constants of ordinary differentiation in the field $\mathcal F$ of meromorphic germs are $\CC$. We use this derivative to detect constant products. The argument with closed forms is related to the method of Ax~\cite{Ax71}. The final rank estimate uses positivity only at the base point, since the arc need not be real on the real axis.

\emph{Constant relations.} For a tuple $f\in(K^*)^l$, let $H_f$ be the real span of the rows $(\ord_T f_i)_i$ for prime divisors $T$ on a normal projective model of $K$. Finitely many rows suffice, so $H_f$ has a rational basis. A constant linear relation among the $\dd\log f_i$ gives a relation on every row by the residue at a general smooth point of $T$. Conversely the complex kernel of this integer matrix is spanned by integral vectors $u$. Each $f^u$ has zero divisor and hence is constant by normality and projectivity. Logarithmic differentiation proves that the constant relation space is exactly $(H_f^\perp)_{\CC}$.

\emph{Relations over the field.} For any closed forms killed by $\partial$, choose a maximal $K$-independent sublist $\theta_i$ and write any remaining form as $\sum_i h_i\theta_i$. Differentiating gives $\sum_i\dd h_i\wedge\theta_i=0$. After extension of scalars to $\mathcal F$, contract with $\partial$ to obtain $\sum_i\dot h_i\theta_i=0$. Independence persists, so all $h_i$ are constants. Thus the relations are generated by constant ones.

\emph{The two ranks.} Suppose some $x_j$ varies, so $\partial\ne0$. Put $H=H_{(x,y)}$ and $V=H_x=H_y$. For the last equality, the ordinary identity $\dot y_j/y_j=\beta\dot x_j/x_j$ shows that $x^u$ is constant exactly when $y^u$ is, for every integral vector $u$. Both projections $H\to V$ are onto. Write
\[
 s=\dim H,\qquad B=\{v-\beta u:(u,v)\in H\}\subset V,\quad b=\dim B .
\]
The forms $\omega_j=\dd\log y_j-\beta\,\dd\log x_j$ are closed and killed by $\partial$. Their constant relation space is $(B^\perp)_{\CC}$ by the first argument. By the second, their rank over $K$ is $b$. Since $\partial$ is nonzero and annihilates all of them,
\begin{equation}\label{lower}
 d_K:=\dim_K\Omega_K=\trdeg_{\CC}K\ge b+1 .
\end{equation}
On a rational basis of $H$, the minors of $L_\tau:(u,v)\mapsto v-\tau u$ belong to $\Q[\tau]$. If $\beta$ is algebraic irrational, take a distinct conjugate $\beta'$, possibly nonreal. Otherwise take a different transcendental number. The same minors vanish at both parameters. As $(L_\beta,L_{\beta'})$ is injective on $H_{\CC}$, we obtain $s\le2b$.

\emph{Positivity at one point.} Since $\dd y_j\wedge\dd\log y_j=0$,
\[
 \sum_j a_j\,\dd y_j\wedge\omega_j=-\beta\,\dd\eta=0,\qquad
 \sum_j a_j\dot y_j\omega_j=0 ,
\]
the second identity following by contraction. The relation space after scalar extension is generated by $(B^\perp)_{\CC}$. Therefore $\sum_j v_j a_j\dot y_j=0$ for every $v\in B$, so $\sum_j v_j a_j y_j$ is constant. Taking universal differentials of these constants gives
\[
 v^TD_y(\dd\log y_j)_j=0,\qquad D_y=\diag(a_j y_j),\quad v\in B .
\]
With $P$ a matrix whose columns form a real basis of $B$, $P^TD_y(0)P$ is positive definite. Its determinant is a nonzero germ, even though the arc need not be real for real parameters. The $b$ conditions are consequently independent on $B\otimes_\R K$ and hence on $V\otimes_\R K$.

Evaluate all $(\dd\log x_j,\dd\log y_j)$ on $\Omega_K^\vee$. This is an injection since the functions generate $K$. Its image lies in $H\otimes_\R K$ by the constant product relations. The second projection onto $V$ from $H$ is surjective, so the last $b$ conditions cut this ambient space by codimension $b$. We obtain
\[
 b+1\le d_K\le s-b\le b ,
\]
a contradiction.
\end{proof}

\section{Complex isolation at irrational exponents}\label{complex}

\begin{proof}[Proof of Theorem~\ref{isolation}]
Suppose a real solution $\delta^*$ is nonisolated in the complex zero set. A positive-dimensional irreducible germ through the point contains a nonconstant holomorphic arc $\delta(t)$ with $\delta(0)=\delta^*$. Indeed, cut the germ by general linear sections through the point down to a curve and parametrize a branch by its normalization, using the local theory of analytic sets \cite{Chi89}. Shrink the parameter disk so that all the chosen logarithms are defined, since $Q_{ij}(\delta^*)>0$.

Put $x_{ij}=Q_{ij}(\delta(t))$, $y_{ij}=x_{ij}^\beta$ and $K=\CC(x_{ij},y_{ij}:i<j)$. In the field obtained by adjoining the $\delta_i$ to $K$ take universal differentials relative to $\CC$. The row equations, with common row value $\mu$, give
\begin{align*}
 \eta&=\sum_{i<j}m_i m_jy_{ij}\,\dd\log x_{ij}\\
 &=-\varepsilon\sum_i m_iR_i\,\dd\delta_i
 =-\varepsilon\mu\,\dd\Big(\sum_i m_i\delta_i\Big)=0 .
\end{align*}
Here we differentiated only the polynomials $Q_{ij}$ and used $y_{ij}/x_{ij}=Q_{ij}^{-\nu}$. By \eqref{squares} the extension $K(\delta)/K$ is finite and separable. The differential map is injective after extension of scalars, so the equality holds in $\Omega_K$ itself. In particular $\dd\eta=0$ in the universal exterior algebra. The chain rule along one arc alone would not give this identity.

Lemma~\ref{powers} makes all $x_{ij}$ constant. Thus every $\delta_i\delta_j$ for $i\ne j$ is constant, and \eqref{squares} makes every $\delta_i^2$ constant. Each holomorphic $\delta_i$ is therefore constant, also when its initial value is zero.
\end{proof}

For comparison, the identity $Q^\gamma=\exp(\gamma\log Q)$ on $Q>0$ makes the real solution set definable in the real exponential field. Its o-minimality \cite{Wil96} also gives finiteness once discreteness is known. Theorem~\ref{count} supplies the explicit bound without this step.

\subsection*{The position equations at full affine rank}
We return to $c=0$, $I=1$ and allow the multiplier to vary.

\begin{cor}\label{physical}
Let $A$ be irrational. At a real Dziobek configuration spanning $\R^{N-2}$ with $c=0$ and $I=1$, take the branches extending the positive distances. The germ of the complex solution set of \eqref{force} with these two normalizations coincides with the germ of the complex orthogonal orbit, with the multiplier fixed at its value at the base point.
\end{cor}
\begin{proof}
Extend the scalar product bilinearly and use the analytic square roots $x_{ij}=r_{ij}$ at the real point. On a complex solution arc put $y_{ij}=x_{ij}^{-\alpha}$. Pair \eqref{force} with $m_i\dd q_i$ and sum. Differentiating $r_{ij}^2=(q_i-q_j)\cdot(q_i-q_j)$ gives
\[
 \sum_{i<j}m_im_j y_{ij}\,\dd\log x_{ij}
 =\tfrac{\lambda}{2}\dd I=0 .
\]
In characteristic zero the map on differentials remains injective on extending a field, as is seen by extending a transcendence basis. Thus the identity descends from the field containing the positions and multiplier to $\CC(x,y)$. Lemma~\ref{powers} with exponent $-\alpha$ gives constant distances. The multiplier is fixed by $\lambda I=U_\alpha$.

Take $N-2$ independent differences from one vertex as the columns of $T$. Full affine dimension in the indicated ambient space makes $T$ square and invertible near the base point. Equation~\eqref{gram} gives $T(t)^TT(t)=T(0)^TT(0)$. Thus $T(t)T(0)^{-1}$ is complex orthogonal. The inner products with these columns determine each remaining difference, and the center condition fixes translation. If the germ contained points outside the orbit arbitrarily close to the base point, one of its finitely many irreducible components would have a nonconstant distance. A general curve section missing the corresponding level away from the base point would give a contradictory arc. Conversely the complex orthogonal action preserves the equations and the chosen local branches.
\end{proof}

\subsection*{Rational exponents}
For rational $\beta=p'/q'$ we have $y_j^{q'}=x_j^{p'}$, hence $\dd\log y_j=\beta\,\dd\log x_j$ also in universal differentials. The second parameter in the rank comparison is unavailable. In particular, $\alpha=1$ gives $\beta=1/3$. Counting isolated real zeros does not prove Newtonian finiteness for arbitrary $N$ and arbitrary positive masses. At $\alpha=0$ the isolation argument likewise does not apply.

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].
\end{sloppypar}

\section*{Declaration of AI use}
This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.

\urlstyle{same}

\end{document}